\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[nopatch=footnote]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=24mm,top=20mm,bottom=22mm,footskip=11mm]{geometry}
\usepackage{indentfirst}
\usepackage{booktabs}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\usepackage{setspace}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}{Conjecture}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}

\theoremstyle{remark}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\@arabic{#1}}
\makeatother

\hypersetup
{
    colorlinks=true,
    linkcolor=blue,
    filecolor=blue,
    urlcolor=blue,
    citecolor=blue,
    pdftitle={Large highly connected subgraphs in graphs of large average degree},
    pdfsubject={Mader's conjecture on highly connected subgraphs},
    pdfkeywords={average degree, vertex connectivity, highly connected subgraphs, separators},
}

\newcommand{\class}{\mathcal F_{k,s}}
\newcommand{\countW}{\mathcal E}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\title{\vspace{-1.2em}\Large\bfseries
    Large highly connected subgraphs in graphs\\ of large average degree}

\author{Jifu Lin\thanks{School of Mathematical Sciences, East China Normal University, Shanghai, China. E-mail: jifulin01@163.com.}
}

\date{}

\begin{document}

\maketitle
\vspace{-2.5em}

\begin{abstract}
    For all positive integers \(k\) and \(s\), every graph of average
    degree at least \(2k-1+\sqrt{k^2+s^2-1}\) contains a
    \((k+1)\)-connected subgraph on at least \(k+s+1\) vertices.
    For \(s=1\), the bound is \(3k-1\) and is best possible for
    every positive integer \(k\). This special case settles Mader's
    1979 average degree conjecture. 
\end{abstract}

{\bf Keywords}: Average degree, connectivity, highly connected subgraph

{\bf MSC 2020}: 05C40, 05C35.

\section{Introduction}\label{sec:intro}

Highly connected subgraphs are among the most basic objects in graph
theory, and a recurring theme is to force them by a density
hypothesis. The systematic study of this question was initiated by
Mader~\cite{mader72}, whose results are standard tools in
structural graph theory. For instance, Mader showed that every
graph with no \(3\)-connected subgraph is \(4\)-degenerate and
hence \(5\)-colourable, which was recently improved to
\(4\)-colourable by Bonnet, Feghali, Nguyen, Scott, Seymour,
Thomass\'e, and Trotignon~\cite{bonnet}. A related line of work asks
for subgraphs that are both highly connected and highly chromatic:
Thomassen conjectured in 1983 that every graph of chromatic number
greater than \(3k\) contains a \((k+1)\)-connected subgraph of
chromatic number greater than \(k\), a conjecture recently proved by
Polavarapu~\cite{polavarapu}.

All graphs are finite, simple, and undirected. We write \(e(G)\) for
the number of edges of a graph \(G\). A graph is \((k+1)\)-connected
if it has at least \(k+2\) vertices and remains connected after the
deletion of any set of at most \(k\) vertices.

In 1972, Mader~\cite{mader72} studied the maximum number of edges
in an \(n\)-vertex graph with no \((k+1)\)-connected subgraph.
For fixed \(n\), this is equivalent to determining the maximum
average degree of such a graph. In 1979, Mader proposed the
following bound, independent of \(n\).

\begin{conjecture}[Mader~\cite{mader}]\label{conj:mader}
For every positive integer \(k\), every graph of average degree at
least \(3k-1\) contains a \((k+1)\)-connected subgraph.
\end{conjecture}

For sufficiently large graphs,
Mader's bound~\cite{mader72} on the number of edges in a graph with
no \((k+1)\)-connected subgraph yields the weaker average degree
condition \((2+\sqrt2)k-1\). The edge bounds of
Yuster~\cite{yuster} and of Bernshteyn and Kostochka~\cite{bk}
reduced the coefficient of \(k\) in a sufficient average degree
condition to \(193/60\) and \(19/6\), respectively. In their study
of the analogous problem for uniform hypergraphs, Ma, Xie, and
Zheng~\cite{ma} showed that, for each fixed \(k\ge2\), the maximum
number of edges in an \(n\)-vertex graph with no
\((k+1)\)-connected subgraph is \(c_kn+O_k(1)\). Krone~\cite[Theorem~1(3)]{krone}
proved that every graph of average degree at least \(3.109k-1\)
contains a \((k+1)\)-connected subgraph on more than \(1.2k\)
vertices.

A natural strengthening of the problem asks for a
\((k+1)\)-connected subgraph of prescribed minimum order. Mader's
theorem from 1972 gives a first result of this type: every graph of
average degree at least \(4k\) contains a \((k+1)\)-connected
subgraph on more than \(2k\) vertices. Carmesin~\cite{car} studied
the contribution of the edges inside successive separators to the
total edge count. His constructions show that, for this order
requirement, the leading coefficient of \(k\) in any sufficient
average degree bound must be at least \(10/3\).
Krone~\cite[Theorem~1(1)]{krone} proved that, for every
\(\sigma\ge\sqrt{2/3}\), average degree at least
\((2+\sigma+1/(3\sigma))k-1\) forces a \((k+1)\)-connected
subgraph on more than \((1+\sigma)k\) vertices.

Related problems have been studied under minimum degree hypotheses
and for edge-connectivity. Krone~\cite{minimum} proved that every
graph of minimum degree at least \(3k-1\) contains a
\((k+1)\)-connected subgraph on more than \(2k\) vertices, and
that every triangle-free graph of average degree at least \(2k\)
contains a \((k+1)\)-connected subgraph on at least \(2k+2\)
vertices. For edge-connectivity, average degree at least \(2k\)
suffices for the existence of a \((k+1)\)-edge-connected
subgraph~\cite{mader71,matula}, that is, a subgraph on at least two
vertices that remains connected after the deletion of any set of at
most \(k\) edges. By contrast, the construction of
Mader~\cite{mader,ma} shows that, for \(k>1\), average degree \(2k\)
does not suffice to force a \((k+1)\)-vertex-connected subgraph.

We prove Conjecture~\ref{conj:mader}. In fact, we prove the
following stronger result, which gives a sufficient average degree
condition for the existence of a \((k+1)\)-connected subgraph of
prescribed minimum order.

\begin{theorem}\label{thm:avg}
Let \(k,s\) be positive integers. Every graph of average degree at least
\[
  2k-1+\sqrt{k^2+s^2-1}
\]
contains a \((k+1)\)-connected subgraph on at least \(k+s+1\) vertices.
\end{theorem}

The order \(k+s+1\) exceeds the minimum possible order \(k+2\)
of a \((k+1)\)-connected graph by \(s-1\). For \(s=1\), the bound
in Theorem~\ref{thm:avg} reduces to \(3k-1\), proving
Conjecture~\ref{conj:mader}.

To see that this bound is best possible for \(s=1\), consider
Mader's construction~\cite{mader,ma}. For a positive integer \(m\),
take \(m\) disjoint copies of \(K_k\) and an independent set \(I\)
of \(k\) additional vertices. Join each vertex of \(I\) to every
vertex of every copy. If a subgraph meets at least two copies,
deleting its vertices in \(I\) disconnects it. If it meets at most
one copy and has more than \(k\) vertices, it contains a vertex
of \(I\) of degree at most \(k\) in the subgraph. Thus the graph
contains no \((k+1)\)-connected subgraph. Its average degree is
\[
  \frac{2m\bigl(k^2+\binom{k}{2}\bigr)}{(m+1)k}
  =\frac{m}{m+1}(3k-1),
\]
which tends to \(3k-1\) as \(m\) tends to infinity for fixed \(k\).

For each fixed \(k\ge2\), Theorem~\ref{thm:avg} gives
\(c_k\le(3k-1)/2\) for the constant \(c_k\) of Ma, Xie, and
Zheng~\cite{ma}. Mader's construction gives the reverse inequality
along the sequence \(n=(m+1)k\). Hence \(c_k=(3k-1)/2\).

The proof of Theorem~\ref{thm:avg} also yields a sharper bound
on the number of edges. Mader's edge conjecture~\cite{mader,ma}
asserts that, for each fixed \(k\ge2\) and all sufficiently large
\(n\), every \(n\)-vertex graph \(G\) with no \((k+1)\)-connected
subgraph satisfies
\[
  e(G)\le \frac{3k-1}{2}(n-k).
\]
Mader's construction attains equality when \(n=(m+1)k\).
Our proof establishes the bound for all \(n\ge k^2+k\), as
asserted in the first part of Carmesin's Conjecture~8.4~\cite{car}.
Indeed, when \(s=1\), the parameter \(\ell\) in
Section~\ref{sec:reduction} equals \(k\). For \(n=k^2+k\),
the bound follows from \eqref{eq:small} with \(p=1\).
For \(n>k^2+k\), it follows from the minimality argument
immediately after \eqref{eq:small}.

The proof of Theorem~\ref{thm:avg} proceeds by repeatedly
separating a graph along sets of \(k\) vertices. Each edge with
both ends in the separator belongs to both sides. In the inductive
step we divide its weight between the two sides in proportion to
the numbers of vertices outside the separator on the respective
sides. A subsequent separation may divide the vertices of an
earlier separator. To keep track of the weights already assigned,
we associate a vector with each vertex.

The rest of the paper is organized as follows. In
Section~\ref{sec:reduction} we formulate a weighted estimate,
Lemma~\ref{lem:weighted}, and deduce Theorem~\ref{thm:avg} from it.
In Section~\ref{sec:matrix} we prove Lemma~\ref{lem:matrix}
by constructing a random vector that depends on a choice of
one side at each successive separation. In Section~\ref{sec:proof} we use the
second moments of this vector to establish Lemma~\ref{lem:weighted}
for graphs of small order and then prove the general case by
induction.

\section{Dividing the separator between two sides}\label{sec:reduction}

Fix positive integers \(k\) and \(s\), and put
\(\ell=\sqrt{k^2+s^2-1}\). Then \(\ell\ge\max\{k,s\}\).
Let \(\class\) denote the class of graphs containing no
\((k+1)\)-connected subgraph on more than \(k+s\) vertices.
It suffices to show that every nonempty graph in \(\class\) has
average degree less than \(2k+\ell-1\).

Let \(H\in\class\) have more than \(k+s\) vertices.
Since \(H\) itself is not \((k+1)\)-connected, deleting at most
\(k\) vertices disconnects \(H\). Choose two vertices in distinct
components of the remaining graph. As \(|V(H)|\ge k+2\), we can
enlarge the deleted set to a set \(S\) of size \(k\) avoiding
both vertices. Partition the components of \(H-S\) into two
nonempty families, and let \(A\) and \(B\) be the unions of their
respective vertex sets. We call any such partition \(A,S,B\) with
\(|S|=k\), \(A,B\) nonempty, and no edges between \(A\) and
\(B\) a \emph{separation} of \(H\). Both sides \(H_U=H[U\cup S]\), for \(U=A,B\), belong
to \(\class\). The quantity \(d=|V(H)|-k\) is additive under
separation, since \(|V(H_U)|-k=|U|\) and \(d=|A|+|B|\).

To divide the contribution of \(H[S]\) between the two sides,
we first count each edge in both directions and include one
diagonal pair at each vertex, following Krone~\cite[Lemma~1]{krone}.
For any graph \(H\), let
\[
 \Omega(H)=\{(i,j)\in V(H)^2:i=j\ \text{or}\ ij\in E(H)\}.
\]
Thus \(|\Omega(H)|=2e(H)+|V(H)|\). We refer to the elements of
\(\Omega(H)\) as counted pairs. To record the weights assigned
at earlier separations, give each vertex \(i\) a vector \(v_i\)
in a common Euclidean space. We require the coordinates of
\(v_i\) to be nonnegative and its norm to be at most one. Define
\[
 C_{ij}=\sqrt{1-\ip{v_i}{v_j}}\quad(i,j\in V(H)),\qquad
 \countW(H)=\sum_{(i,j)\in\Omega(H)} C_{ij}.
\]
By nonnegativity and Cauchy--Schwarz, \(0\le C_{ij}\le1\).
If all vectors are zero, then \(\countW(H)=|\Omega(H)|\).
To see how the square root allows us to assign a fraction of the
count to one side, take any \(k\)-set \(S\subseteq V(H)\) and
\(0<p\le1\). Assign the one-dimensional vector \(\sqrt{1-p^2}\)
to each vertex of \(S\) and zero to every other vertex. Then
\(C_{ij}=p\) for \(i,j\in S\) and \(C_{ij}=1\) otherwise.

For an arbitrary vector assignment, put \(R=V(H)\setminus S\).
We give each counted pair in \(S\times S\) a fraction \(p\) of
its current weight and retain the full weight of every other
counted pair. Define
\[
 \countW_p(H;S)=\countW(H)-(1-p)\countW(H[S]),\qquad
 z=\sum_{i\in R}v_i+p\sum_{i\in S}v_i .
\]
If the two sides of a separation receive complementary fractions
of the count on \(S\), their weighted counts sum to \(\countW(H)\).
Using the same fractions in the definition of \(z\) ensures that
the two vector sums add to \(\sum_{i\in V(H)}v_i\). The estimate
below holds for any \(k\)-set \(S\), whether or not it separates
\(H\).

\begin{lemma}\label{lem:weighted}
Let \(H\in\class\) and let \(S\subseteq V(H)\) have size \(k\).
Suppose that \(d=|R|>0\), and set \(b=d/\ell\). For every
assignment of vectors as above and every \(0<p\le\min\{1,b\}\),
\begin{equation}\label{eq:side}
 2b\bigl(\countW_p(H;S)-(2k+\ell)d\bigr)+\norm{z}^2
 \le k^2p^2+b^2 .
\end{equation}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:avg} assuming Lemma~\ref{lem:weighted}]
Let \(H\) be a nonempty graph in \(\class\), and put
\(d=|V(H)|-k\). If \(|V(H)|\le k\), then the average degree of
\(H\) is at most \(k-1\). Now suppose that \(0<d\le k\ell\).
Take any \(k\)-set \(S\subseteq V(H)\), set all vectors to zero,
and choose \(p=b/k=d/(k\ell)\). This choice satisfies
\(0<p\le\min\{1,b\}\). The diagonal pairs contribute \(d+kp=d+b\)
to \(\countW_p(H;S)\), and the remaining pairs contribute
\(2e(H)-2(1-p)e(H[S])\). Since \(z=0\) and \(k^2p^2+b^2=2b^2\),
dividing \eqref{eq:side} by \(2b\) and cancelling \(b\) gives
\begin{equation}\label{eq:small}
 2e(H)-(2k+\ell-1)d\le 2(1-p)e(H[S]).
\end{equation}
The right-hand side is at most \(k(k-1)\), since
\(2e(H[S])\le k(k-1)\). As \(k(k-1)<(2k+\ell-1)k\), we obtain
\(2e(H)<(2k+\ell-1)|V(H)|\).

For \(d>k\ell\) we show that \(2e(H)\le(2k+\ell-1)d\).
Suppose otherwise, and choose a graph \(H\in\class\) of minimum
order subject to \(d>k\ell\) and \(2e(H)>(2k+\ell-1)d\).
Since \(d>k\ell\ge s\), the graph \(H\) has a separation \(A,S,B\).
For \(U=A,B\), put \(p_U=\min\{1,|U|/(k\ell)\}\).
If \(|U|\le k\ell\), apply \eqref{eq:small} to \(H_U\) with the
set \(S\). If \(|U|>k\ell\), then \(p_U=1\) and the choice of
\(H\) gives \(2e(H_U)\le(2k+\ell-1)|U|\), since \(H_U\) has
smaller order than \(H\). In either case,
\[
 2e(H_U)\le (2k+\ell-1)|U|+2(1-p_U)e(H[S]).
\]
Since \(|A|+|B|>k\ell\), either one of \(p_A,p_B\) equals one
or their sum is \((|A|+|B|)/(k\ell)>1\). Thus \(p_A+p_B\ge1\).
Adding the two bounds and using
\(e(H)=e(H_A)+e(H_B)-e(H[S])\), we obtain
\(2e(H)\le(2k+\ell-1)d\), a contradiction. Since \(d<|V(H)|\),
this proves the required strict bound on the average degree.
\end{proof}

\section{Choosing a side at random}\label{sec:matrix}

To prove Lemma~\ref{lem:weighted} for \(d\le\ell\), we shall
apply \(2xy\le ux^2+y^2/u\) to each counted pair \((i,j)\).
The choice of \(u>0\) may depend on the pair. We take
\(u=\E[X_iX_j]\), where the random variables \(X_i\) have a
fixed weighted sum. This condition will allow us to bound the
sum of the quadratic terms \(ux^2\). The following lemma gives
a choice of \(X\) for which we can also bound the sum of the
reciprocals \(1/u\).

\begin{lemma}\label{lem:matrix}
Let \(G\in\class\) have \(n\ge k+1\) vertices, and assign a
weight \(w_i>0\) to each vertex \(i\in V(G)\). There exists a
finitely supported random vector \(X=(X_i)_{i\in V(G)}\) with
nonnegative entries such that
\[
  \E X_i=1\quad\text{for all }i,\qquad
  \sum_i w_iX_i=\sum_i w_i\quad\text{almost surely}.
\]
Moreover, the second moments \(W_{ij}=\E[X_iX_j]\) satisfy
\(W_{ij}\ge1\) for all \((i,j)\in\Omega(G)\) and
\begin{equation}\label{eq:recip}
  I_G(W):=\sum_{(i,j)\in\Omega(G)}\frac1{W_{ij}}
  \le k^2+2k(n-k)+s^2.
\end{equation}
\end{lemma}

\begin{proof}
We proceed by induction on \(n\), proving the assertion for all
positive vertex weights at each order. If \(k+1\le n\le k+s\),
take \(X_i=1\) for every \(i\). Then \(W_{ij}=1\) for all \(i,j\).
Since \((n-k)^2\le s^2\), we have
\(I_G(W)=|\Omega(G)|\le n^2\le k^2+2k(n-k)+s^2\).

Suppose that \(n>k+s\), and choose a separation \(A,S,B\) of
\(G\) as in Section~\ref{sec:reduction}. We shall choose one of
the two sides with probability proportional to the total weight
of its vertices outside \(S\). For \(T\subseteq V(G)\), write
\(w(T)=\sum_{i\in T}w_i\), and put
\[
  \alpha=\frac{w(A)}{w(A)+w(B)},\qquad \beta=1-\alpha.
\]
Since \(A\) and \(B\) are nonempty, \(k+1\le |V(G_U)|<n\)
for \(U=A,B\). Apply the induction hypothesis to \(G_A\) with
weights \(w_i/\alpha\) on \(A\) and \(w_i\) on \(S\), and to
\(G_B\) with weights \(w_i/\beta\) on \(B\) and \(w_i\) on \(S\).
Denote the resulting vectors by \(X^A,X^B\) and their second
moment matrices by \(W^A,W^B\), respectively.

With probability \(\alpha\), sample \(X^A\), multiply its entries
on \(A\) by \(1/\alpha\), and extend it by zero on \(B\).
With probability \(\beta\), sample \(X^B\), multiply its entries
on \(B\) by \(1/\beta\), and extend it by zero on \(A\).
In either case leave the entries on \(S\) unchanged. The resulting
vector \(X\) is nonnegative and has finite support.

\begin{claim}\label{cl:scale}
For every vertex \(i\), we have \(\E X_i=1\). Moreover,
\(\sum_i w_iX_i=\sum_i w_i\) almost surely and \(W_{ij}\ge1\)
for every \((i,j)\in\Omega(G)\).
\end{claim}

For \(i\in A\), we have
\(\E X_i=\alpha\E[X_i^A]/\alpha=1\), and the same calculation
applies to \(B\) with \(\beta\) in place of \(\alpha\).
For \(i\in S\), the conditional mean is one for either choice of
side. By induction, the weighted sum \(\sum_i w_iX_i\) equals
\(w(A)/\alpha+w(S)\) if we choose \(G_A\) and
\(w(B)/\beta+w(S)\) if we choose \(G_B\). Both expressions equal
\(w(V(G))\) by the definition of \(\alpha\) and \(\beta\).

If \(i,j\in A\), then \(W_{ij}=W^A_{ij}/\alpha\), since the
product is scaled by \(1/\alpha^2\) with probability \(\alpha\)
and is zero otherwise. If \(i\in A\) and \(j\in S\), only the
first factor is scaled, so \(W_{ij}=W^A_{ij}\). The same formulas
hold with \(B,\beta,W^B\) in place of \(A,\alpha,W^A\).
For \(i,j\in S\), conditioning on the choice of side gives
\[
  W_{ij}=\alpha W^A_{ij}+\beta W^B_{ij}.
\]
No pair in \(\Omega(G)\) has one vertex in \(A\) and the other
in \(B\). The preceding formulas and the induction hypothesis
therefore give \(W_{ij}\ge1\) for every counted pair.

\begin{claim}\label{cl:inverse}
The matrix \(W\) satisfies \eqref{eq:recip}.
\end{claim}

We compare \(I_G(W)\) with
\(\alpha I_{G_A}(W^A)+\beta I_{G_B}(W^B)\).
For each counted pair in \(S\times S\), convexity of \(x\mapsto1/x\)
on the positive reals gives
\(1/W_{ij}\le\alpha/W^A_{ij}+\beta/W^B_{ij}\).
For pairs within \(A\) or within \(B\), the two sums agree term
by term by the formulas for \(W_{ij}\).
For a counted pair between \(A\) and \(S\), the contribution to
\(I_G(W)\) exceeds the corresponding term in the weighted sum by
\(\beta/W^A_{ij}\le\beta\). There are at most \(2k|A|\) such
ordered pairs. Likewise, each of the at most \(2k|B|\) counted
pairs between \(B\) and \(S\) contributes an excess of at most
\(\alpha\). Summing these bounds and applying the induction
hypothesis to both sides, we obtain
\begin{align*}
  I_G(W)
    &\le \alpha I_{G_A}(W^A)+\beta I_{G_B}(W^B)
           +2k(\beta |A|+\alpha |B|)\\
    &\le k^2+s^2+2k\bigl(\alpha |A|+\beta |B|
                           +\beta |A|+\alpha |B|\bigr)\\
    &= k^2+2k(n-k)+s^2 .\qedhere
\end{align*}
\end{proof}

\section{Proof of the weighted estimate}\label{sec:proof}

The proof of Lemma~\ref{lem:weighted} splits according to whether
\(d\le\ell\) or \(d>\ell\). In the first case we use \(p\le b\le1\)
to estimate the contribution of pairs between \(R\) and \(S\).
In the second case \(b>1\) allows us to assign the two sides
of a separation admissible fractions whose sum is one.

\begin{proof}[Proof of Lemma~\ref{lem:weighted} for \(b\le1\)]
Since \(|R|\ge1\) and \(p>0\), we may apply Lemma~\ref{lem:matrix}
to \(H\) with \(w_i=1\) on \(R\) and \(w_i=p\) on \(S\).
With \(X,W\) as in that lemma, put
\[
  D=\sum_{i,j\in V(H)} w_iw_jW_{ij}C_{ij}^2 .
\]
Here the sum includes pairs outside \(\Omega(H)\).

\begin{claim}\label{cl:moments}
We have
\begin{equation}\label{eq:moments}
  D+\norm{z}^2\le (d+kp)^2,\qquad
  \sum_{i\in R,\,j\in S}W_{ij}\le |R||S|.
\end{equation}
\end{claim}
Substituting \(C_{ij}^2=1-\ip{v_i}{v_j}\) and
\(W_{ij}=\E[X_iX_j]\) in the definition of \(D\), we obtain
\[
  D=\E\left[\left(\sum_i w_iX_i\right)^2\right]
      -\E\left[\norm{\sum_i w_i X_i v_i}^2\right].
\]
The first expectation equals \((d+kp)^2\), since
\(\sum_i w_iX_i=d+kp\) almost surely. The vector
\(\sum_i w_iX_i v_i\) has mean \(z\), as \(\E X_i=1\) for every
\(i\). By convexity of the squared norm, the second expectation
is at least \(\norm{z}^2\). This proves the first inequality.

For the second inequality, put \(T=\sum_{i\in R}X_i\) and
\(U=\sum_{i\in S}X_i\). Then \(\E T=|R|\), \(\E U=|S|\), and
\(T+pU=|R|+p|S|\) almost surely. Hence
\[
  \E[TU]-|R||S|
  =\E\bigl[(T-|R|)(U-|S|)\bigr]
  =-\frac{\E[(T-|R|)^2]}{p}\le 0.
\]
Since \(\E[TU]=\sum_{i\in R,\,j\in S}W_{ij}\), this proves
\eqref{eq:moments}.

We now bound \(2b\countW_p(H;S)\) by summing over counted pairs.
Only pairs between \(R\) and \(S\) require a correction term.

\begin{claim}\label{cl:count}
The weighted count satisfies
\begin{equation}\label{eq:combine}
 2b\countW_p(H;S)\le D+b^2 I_H(W)+2dk(2b-p-b^2).
\end{equation}
\end{claim}
Fix \((i,j)\in\Omega(H)\) and write \(u=W_{ij}\ge1\) and
\(c=C_{ij}\le1\). If both vertices lie in \(R\) or both lie
in \(S\), then \(w_i=w_j\). The pair contributes \(2bw_i c\)
to \(2b\countW_p(H;S)\), and completing the square gives
\[
  2bw_i c\le w_iw_j u c^2+\frac{b^2}{u}.
\]

For a pair between \(R\) and \(S\), the contributions to
\(2b\countW_p(H;S)\) and \(D\) are \(2bc\) and \(puc^2\),
respectively, since \(w_iw_j=p\). Writing \(2bc=2pc+2(b-p)c\)
and using \(2c\le uc^2+1/u\), \(c\le1\), and \(p\le b\), we obtain
\begin{align*}
 2bc
 &\le p(uc^2+1/u)+2(b-p)\\
 &= puc^2+\frac{b^2}{u}
       +(b-p)(2-1/u)+\frac{b-b^2}{u}\\
 &\le puc^2+\frac{b^2}{u}+(b-p)u+b-b^2 .
\end{align*}
The last inequality follows from \(2-1/u\le u\) and \(1/u\le1\),
since \(b-p\) and \(b-b^2\) are both nonnegative.

By symmetry and nonnegativity of \(W\), the second inequality
in \eqref{eq:moments} bounds the sum of \(u\) over the counted
pairs between \(R\) and \(S\), in both directions, by \(2dk\).
There are at most \(2dk\) such pairs. Hence the sum of the terms
\((b-p)u+b-b^2\) is at most \(2dk(2b-p-b^2)\).
Over all counted pairs, the terms \(b^2/u\) sum to \(b^2I_H(W)\),
and the quadratic terms sum to at most \(D\), since every summand
of \(D\) is nonnegative. This proves \eqref{eq:combine}.

Adding \(\norm{z}^2\) to both sides of \eqref{eq:combine} and
applying \eqref{eq:moments} and \eqref{eq:recip}, we obtain
\begin{align*}
  2b\countW_p(H;S)+\norm{z}^2
   &\le (d+kp)^2+b^2(k^2+2kd+s^2)+2dk(2b-p-b^2)\\
   &=k^2p^2+4kbd+d^2+b^2(k^2+s^2)\\
   &=k^2p^2+2b(2k+\ell)d+b^2 .
\end{align*}
In the first equality, the terms \(2dkp\) and \(2dkb^2\) cancel
with the corresponding terms in \(2dk(2b-p-b^2)\).
The last equality follows from \(d=b\ell\) and
\(k^2+s^2=\ell^2+1\), which give \(b^2(k^2+s^2)=d^2+b^2\).
Rearranging yields \eqref{eq:side}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:weighted} for \(b>1\)]
We proceed by strong induction on \(d\), proving the estimate
simultaneously in all finite dimensions. The case \(d\le\ell\)
has just been proved. We first prove the estimate for the full count.
We then incorporate the factor \(p\) by adding one coordinate
to each vector.

\begin{claim}\label{cl:full}
Inequality \eqref{eq:side} holds for \(p=1\).
\end{claim}

When \(p=1\), we have \(\countW_p(H;S)=\countW(H)\) and
\(z=\sum_i v_i\), so neither quantity depends on \(S\).
Since \(d>\ell\ge s\), choose a separation \(A,T,B\) of \(H\).
For \(U\in\{A,B\}\), put
\[
  b_U=|U|/\ell,\qquad p_U=b_U/b,\qquad
  z_U=\sum_{i\in U}v_i+p_U\sum_{i\in T}v_i.
\]
We have \(b_A+b_B=b\) and \(p_A+p_B=1\). Since \(b>1\),
each fraction satisfies \(0<p_U\le\min\{1,b_U\}\). Moreover,
\(0<|U|<d\), so the induction hypothesis applies to \(H[U\cup T]\)
with the set \(T\) and the fraction \(p_U\). Divide each of the
two inequalities by the corresponding \(b_U\) and add them.
The two weighted counts sum to \(\countW(H)\), since pairs inside
\(T\) receive a total coefficient of one and each remaining
counted pair belongs to exactly one side. Using
\(\sum_U p_U^2/b_U=1/b\), we obtain
\[
  2\bigl(\countW(H)-(2k+\ell)d\bigr)
     +\frac{\norm{z_A}^2}{b_A}+\frac{\norm{z_B}^2}{b_B}
     \le k^2/b+b.
\]
Each \(v_i\) with \(i\in T\) has coefficient \(p_A+p_B=1\) in
\(z_A+z_B\). Thus \(z_A+z_B=\sum_i v_i\), and Cauchy--Schwarz gives
\[
 \norm{\sum_i v_i}^2=\norm{z_A+z_B}^2
 \le (b_A+b_B)\left(\frac{\norm{z_A}^2}{b_A}
                    +\frac{\norm{z_B}^2}{b_B}\right).
\]
Multiplying the bound on the weighted count by \(b=b_A+b_B\)
and applying this inequality gives \eqref{eq:side} with \(p=1\),
proving Claim~\ref{cl:full}.

\begin{claim}\label{cl:coordinate}
Inequality \eqref{eq:side} holds for every \(0<p\le1\).
\end{claim}

We modify the vectors so that the weight of each pair in
\(S\times S\) is multiplied by \(p\) and no other weight
decreases. For the original \(k\)-set \(S\), put
\[
 v'_i=\begin{cases}
 (pv_i,\sqrt{1-p^2}) & i\in S,\\
 (v_i,0) & i\notin S.
 \end{cases}
\]
All coordinates of \(v'_i\) are nonnegative. For \(i\in S\),
the squared norm is \(p^2\norm{v_i}^2+1-p^2\le1\), and for
\(i\notin S\) the norm is unchanged. For \(i,j\in S\), the new
weight is \(\sqrt{p^2(1-\ip{v_i}{v_j})}=pC_{ij}\). If exactly
one of \(i,j\) lies in \(S\), their inner product is multiplied
by \(p\le1\). Since the original inner product is nonnegative,
the weight of the pair cannot decrease. Pairs in \(R\times R\)
retain their weights. Thus the full count for the vectors \(v'_i\)
is at least \(\countW_p(H;S)\). Moreover,
\[
 \sum_i v'_i=(z,k\sqrt{1-p^2}),\qquad
 \norm{\sum_i v'_i}^2=\norm{z}^2+k^2(1-p^2).
\]
Apply Claim~\ref{cl:full} to the vectors \(v'_i\) in the larger
space. Replacing their full count by the lower bound
\(\countW_p(H;S)\) and subtracting \(k^2(1-p^2)\) from both
sides gives \eqref{eq:side}.
\end{proof}

\section*{AI Declaration}

Generative AI tools were used to assist in exploring proof strategies, simplifying proof methods, and drafting and revising this manuscript. The author checked and revised the manuscript, verified all mathematical arguments and results, and takes full responsibility for its content.

\end{document}